\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.06in,headheight=14pt,headsep=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={Euler characteristics and Betti numbers of manifolds with disjoint prescribed nonfaces},pdfauthor={Tom Light}}
\newcommand{\kk}{\mathbf k}
\newcommand{\mm}{\mathfrak m}
\newcommand{\Soc}{\operatorname{Soc}}
\newcommand{\lk}{\operatorname{lk}}

\newcommand{\omR}{\omega_R}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{\bfseries Euler characteristics and Betti numbers of\\manifolds with disjoint prescribed nonfaces}
\author{Tom Light}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}

\begin{abstract}
We prove Sparla's upper bound for the Euler characteristic of a centrally symmetric triangulated manifold of even dimension, with no restriction on the number of vertices. We characterize equality, including the exceptional case of $4r+4$ vertices in dimension $2r$. More generally, we prove Novik's conjectured bound for manifolds with disjoint prescribed nonfaces. The same bound holds for the total mod-two Betti number minus two, and the nonfaces may have different sizes. We also give sharp upper bounds for all the $h$-numbers of a Buchsbaum complex with these nonfaces. The proof combines a socle estimate for a quotient of the face ring by one more linear form than its dimension with a comparison of Hilbert functions.
\end{abstract}

\section{The bound}

Let $M$ be a triangulated closed $2r$-manifold on $n$ vertices, $r\ge1$. Suppose $A_1,\dots,A_k$ are disjoint nonfaces of cardinalities $p_i\ge2$, with $\ell=n-\sum_i p_i$ other vertices. We allow $k=0$ and do not assume that $M$ is connected. Let $L$ consist of all subsets of the vertex set avoiding each $A_i$ as a subset, so $M\subseteq L$. Put
\[
 d=2r+1,\qquad m=d+1,\qquad s=r+1,\qquad D=n-k.
\]
The largest face of $L$ has size $D$, so $D\ge d$. Define
\begin{equation}\label{series}
 P_j=[t^j]P(t),\qquad P(t)=(1-t)^{m-D}\prod_{i=1}^k (1+t+\cdots+t^{p_i-1}).
\end{equation}
We use the polynomial definition of $\binom{x}{j}$ for $j\ge0$, and put $\binom{x}{j}=0$ for $j<0$.
\begin{theorem}\label{main}
With $b_i=\dim_{\mathbb F_2}H_i(M;\mathbb F_2)$,
\begin{equation}\label{result}
 (-1)^r(\chi(M)-2)\ \le\ \sum_{i=0}^{2r}b_i-2
 \ \le\ \frac{P_s}{\binom{2r+1}{r+1}}.
\end{equation}
If $P_s=0$, equality holds throughout. If $P_s>0$, equality between the extremes holds precisely when $M$ contains the full $r$-skeleton of $L$, except when $k=m$, $p_i=2$ for every $i$ and $\ell=0$. In the exceptional case equality between the extremes holds precisely when $\sum b_i=4$ and $\widetilde b_i=0$ for $0\le i<r$ of parity opposite to $r$, where $\widetilde b_i$ denotes the reduced Betti number.
\end{theorem}

\paragraph{Relation to earlier bounds.} For $p_i=p$ the comparison of the two extremes proves Conjecture 6.2 of Novik \cite{NSym}. Her complex $\Lambda(p,k,\ell)$ is exactly $L$. The rank numbers $F_j(S)$ there have generating series $(1-t)^{d-D}\prod_i(1+\cdots+t^{p_i-1})$, so $F_s(S)-F_{s-1}(S)=P_s$. Also $\widetilde\chi(M)-1=\chi(M)-2$. Novik \cite[Theorem 4.8]{NSym} proved the Euler characteristic estimate for $n\ge6r+3$ and the total Betti number estimate for $n\ge9r+4$ for equal block sizes. Novik and Swartz \cite[arXiv version, Remark 4.6]{NS} explain that an earlier proposed implication from Conjecture 6.1 is erroneous. No group action or primality is needed here. For dimension zero the numerical bound is an identity, since $P_1=n-2$.

When $k=0$, $P_s=\binom{n-r-2}{r+1}$. The Euler bound in this case is K\"uhnel's conjecture, proved by Novik and Swartz \cite[arXiv version, Theorem 4.4]{NS}. They explain in \cite[Section 6, before Theorem 6.4]{NSB} that their proof also bounds a weighted sum of reduced Betti numbers. In the notation of \eqref{total} below their sum has coefficient one on $\beta_{r-1}$, whereas the total Betti number gives coefficient two.

\paragraph{Sparla's inequality.}
A centrally symmetric simplicial complex admits an involution fixing no nonempty face setwise. Its vertex set is therefore partitioned into pairs forming nonedges. In this case $n=2k$, $p_i=2$ and $\ell=0$, and
\begin{equation}\label{sparla}
 P_s=4^s\binom{(k-1)/2}{s}.
\end{equation}
In particular,
\[
 (-1)^r\binom{2r+1}{r+1}(\chi(M)-2)
 \le 4^{r+1}\binom{(k-1)/2}{r+1}.
\]
This is the inequality in Sparla's Upper Bound Conjecture 4.4 \cite{Sparla98}, also stated in \cite{Sparla,KN}. Sparla treated combinatorial four-manifolds in \cite[Theorem 4.1]{Sparla98}. Novik's ICM survey \cite[Section 8]{ICM} highlights the range $2k<6r+4$. Klee and Novik \cite[Section 5]{KN} proved the bound when the only possible nonzero reduced Betti numbers occur in degrees $r$ and $2r$. They also disproved the necessity of the original skeleton condition at $2k=4r+4$. Theorem~\ref{main} gives the replacement criterion there.

To check \eqref{sparla}, note that $D=k$ and $m=2s$. Put $z=t/(1-t)^2$ and compute formal residues over $\mathbb Q$. Since $dz/z=(1+t)dt/(t(1-t))$ and $1+4z=((1+t)/(1-t))^2$, we get
\[
 P_s=\operatorname{Res}_{t=0}
  \left(\frac{1+t}{1-t}\right)^k z^{-s}\frac{dt}{t}
   =[z^s](1+4z)^{(k-1)/2}.
\]

\paragraph{Proof strategy.} We use reduced Betti numbers $\beta_i=\dim_{\kk}\widetilde H_i(M;\kk)$ over an infinite field $\kk$ of characteristic two. Extending $\mathbb F_2$ does not change their values. By Poincar\'e duality, including for a disjoint union,
\begin{align}
 \sum_{i=0}^{2r} b_i-2 &=\beta_r+2\sum_{i=0}^{r-1}\beta_i,\label{total}\\
 (-1)^r(\chi(M)-2)&=\beta_r+2\sum_{i=0}^{r-1}(-1)^{r-i}\beta_i.\nonumber
\end{align}
This proves the first inequality. The factor two in \eqref{total} explains our use of $2r+2$ linear forms in a ring of dimension $2r+1$. Section~\ref{soclesec} bounds the contributions from the lower homology groups by subspaces annihilated by all variables. Removing each such subspace leaves all higher degrees unchanged. Sections~\ref{splitsec} and~\ref{coeffsec} compare the resulting dimensions to $P_j$. The comparison is needed only in degrees where a Betti number is nonzero. We combine these facts in Section~\ref{equality}.

\section{A quotient of the face ring}\label{soclesec}
For a complex $X$ let $\kk[X]$ be the polynomial ring on the vertices modulo the squarefree monomials of nonfaces. All variables have degree one. Let $\mm$ be the ideal generated by the variables and $\Soc B=0:_B\mm$.

\begin{lemma}\label{kos}
Let $X$ be a closed orientable homology $(d-1)$-manifold over $\kk$, $d\ge 3$, with orientability understood componentwise. Let $R=\kk[X]$, $m=d+1$, and let $B=R/(w_1,\ldots,w_m)$ be finite-dimensional for linear forms $w_i$. For $1\le j\le d-1$,
\begin{equation}\label{star}
 \dim(\Soc B)_j\ \ge\ \binom mj\dim\widetilde H_{j-1}(X;\kk)-\dim B_{m-j}.
\end{equation}
\end{lemma}

\begin{proof}
We recall the local cohomology calculation. For $q<d$, $H^q_{\mm}(R)$ is concentrated in degree zero, with dimension $\dim\widetilde H_{q-1}(X;\kk)$. For $q=d$, let $\omR$ be the graded dual, so that $(\omR)_a=\operatorname{Hom}_{\kk}(H^d_{\mm}(R)_{-a},\kk)$. Then
\begin{equation}\label{canonical}
 (\omR)_{\ge1}\simeq R_{\ge1}\quad\text{as graded $R$-modules}.
\end{equation}
Here a subscript $\ge 1$ denotes the sum of the positive degrees.

To see this, take the \v Cech complex on the vertex variables. The summand for a face $F$ in cohomological degree $|F|$ is the localization obtained by inverting its variables. In multidegree $u$, let $P$ and $T$ be the positive and negative supports of $u$. The summand is one-dimensional if $T\subseteq F$ and $P\cup F\in X$, and zero otherwise. If $P\ne\varnothing$, toggling a fixed vertex of $P$ contracts the complex. If $P=\varnothing$, its cohomology is $\widetilde H^{q-1}(X;\kk)$ when $T=\varnothing$. For nonempty $T\in X$ it is
\[
 H^{q-1}(X,\operatorname{cost}_X T;\kk)
   \simeq \widetilde H^{q-|T|-1}(\lk_X T;\kk),
 \qquad \operatorname{cost}_X T=\{F\in X:T\not\subseteq F\},
\]
and it vanishes for nonfaces. Each nonempty face link has the homology of a sphere of dimension $d-|T|-1$. For a triangulation of a topological manifold this follows by computing the local homology at a point in the relative interior of $T$. In top degree the dual relative homology generator for a nonempty face is the image of its component's fundamental class. This image is nonzero, since some facet contains the face, every facet of that component has nonzero coefficient in the fundamental cycle, and there are no chains one degree higher. For $\varnothing\ne T\subseteq T'=T\cup\{v\}\in X$, we have $\operatorname{cost}_X T\subseteq\operatorname{cost}_X T'$. Multiplication by $x_v$ on the dual, from support $T$ to support $T'$, is induced by the resulting quotient on relative chains. Indeed the map on cochains in the opposite direction includes the summands indexed by faces containing $T'$ among those containing $T$. The chosen generators therefore agree under multiplication. For unchanged negative support multiplication acts by the identity on the corresponding cochains. Sending each nonconstant monomial of $R$ to the specified dual generator in its multidegree gives \eqref{canonical}.

Take the double complex given by the Koszul complex on $w_1,\ldots,w_m$ in degrees $-m,\ldots,0$ and the \v Cech complex just used. Give a Koszul generator internal degree one, so both differentials have internal degree zero. Computing Koszul homology first leaves only the unlocalized term in the \v Cech direction. Indeed each Koszul homology module is finite over $B$ and thus vanishes after any vertex variable is inverted. In particular the total cohomology in degree zero is $B$ as a graded $R$-module.

In the other order the spectral sequence is
\begin{equation}\label{page}
 E_1^{-a,q}=\bigwedge^a\kk^m\otimes H^q_{\mm}(R)(-a),
 \qquad d_s:E_s^{p,q}\longrightarrow E_s^{p+s,q-s+1},
\end{equation}
where $V(-a)_i=V_{i-a}$. The first differential is Koszul multiplication. For $q<d$ every entry in column $-a$ is concentrated in internal degree $a$ on every page. Hence no differential between two such rows can be nonzero. No terms above row $d$ occur.

Fix $1\le j\le d-1$. The term $E_1^{-j,j}$ has dimension $\binom mj\dim\widetilde H_{j-1}(X;\kk)$ and has no nonzero outgoing differential. An incoming differential on page $h$ starts at $(-j-h,j+h-1)$. Its only possible nonzero instance is on page $h=m-j\ge2$ from $(-m,d)$. In internal degree $j$ the source is a subquotient of
\[
 (E_2^{-m,d})_j
   \simeq \{u\in H^d_{\mm}(R)_{j-m}: w_i u=0\ \text{for all }i\}.
\]
Dualizing this kernel gives $(\omR/(w_1,\ldots,w_m)\omR)_{m-j}$. Its dimension is $\dim B_{m-j}$ by \eqref{canonical}, since $m-j\ge2$ and both the target degree $m-j$ and the source degree $m-j-1$ of the dual multiplication maps are positive. No identification in degree zero is required, even for disconnected $X$.

Finally use the descending filtration by the first index on total degree zero. Its graded pieces are $F^pB/F^{p+1}B=E_\infty^{p,-p}$. All pieces with $p>-j$ are supported in degrees less than $j$. Since the filtration is finite and $E_\infty^{-j,j}$ is supported in degree $j$, it follows that
\[
 (F^{-j+1}B)_j=0,\qquad (F^{-j}B)_j\simeq E_\infty^{-j,j},
 \qquad (F^{-j}B)_{j+1}=0.
\] Multiplication by any variable preserves the filtration and raises internal degree by one. The indicated copy of $E_\infty^{-j,j}$ is therefore in the socle. Subtracting the dimension bound for the possible incoming image proves \eqref{star}.
\end{proof}

\begin{lemma}\label{vanish}
Suppose $X$ is as in Lemma~\ref{kos} and all its vertex links have the weak Lefschetz property. For generic linear forms $w_1,\ldots,w_{d+1}$ we have $B_i=0$ for $i>\lceil d/2\rceil$. In particular
\begin{equation}\label{soclebound}
 \dim(\Soc B)_j\ge \binom{d+1}{j}\dim\widetilde H_{j-1}(X;\kk),
 \qquad 1\le j\le\lfloor d/2\rfloor.
\end{equation}
\end{lemma}
\begin{proof}
We include the argument of Swartz \cite[Theorem 4.26]{Sw}. For each vertex $v$, the face ring of its closed star is $\kk[\lk_X v][x_v]$. After quotienting by the first generic form, we can eliminate $x_v$. The remaining $d$ forms restrict to generic linear forms on the link. Indeed, for a fixed first form with nonzero coefficient of $x_v$, restriction followed by elimination is surjective on the space of linear forms. On a link of dimension $d-2$, take a generic Artinian reduction by $d-1$ forms. It is Gorenstein of socle degree $d-1$. The weak Lefschetz property says a further generic form acts by multiplication of maximal rank in every degree. After a surjective step all later steps are surjective because the algebra is generated in degree one. The Hilbert function is therefore unimodal, and by Gorenstein symmetry the map onto degree $\lceil d/2\rceil$ is surjective. Thus the star quotient by all $d+1$ forms vanishes from degree $\lceil d/2\rceil$ on.

Multiplication by $x_v$ maps this star quotient onto $x_vB$, raising degree by one. Indeed each monomial of a nonface of the star becomes zero in $R$ after multiplication by $x_v$. The sum of these images is $B_{\ge1}$. Taking the intersection of the finitely many open conditions gives the vanishing. Now use $d+1-j>\lceil d/2\rceil$ in \eqref{star}.
\end{proof}

Lemma~\ref{kos} gives \eqref{soclebound} for every tuple of forms with the stated vanishing, in particular for the choices in Murai and Nevo \cite[Conjecture 5.9]{MN}. Indeed their Lemma 5.3 gives precisely this vanishing, so we obtain their conjectured socle bound under its stated link assumption. Compare also Murai \cite[Theorem 4.2]{Mu}, which gives an ideal with the indicated dimensions in low degrees. Here the required subspaces are annihilated by all variables. In dimensions below two the only possible low-degree assertion for a connected complex uses $\widetilde\beta_0=0$. The argument for Lemmas~\ref{kos} and \ref{vanish} works over any infinite field with the stated orientability and link hypotheses. 

In characteristic two every closed homology manifold is orientable, and the Lefschetz property of homology spheres follows from the anisotropy theorem of Papadakis and Petrotou, in the form of Karu and Xiao \cite[Theorem 1.2]{KX}. In the application here $d=2r+1$, and only surjectivity onto degree $r+1$ on the reduced link is needed. For clarity, that theorem states in particular that a nonzero element $u$ of degree $r-1$ in the generic Artinian reduction of the link satisfies $\lambda^2u^2\ne0$ for $\lambda$ the sum of the vertex variables. If $\lambda^2u=0$, multiplication by $u$ contradicts this assertion. Thus $\lambda^2$ acts injectively from degree $r-1$ to $r+1$. The graded dimensions agree, so the map is onto, as is multiplication by $\lambda$ from degree $r$. Surjectivity is open and therefore holds for generic data. We can extend scalars to a rational function field for generic choices.

At the middle degree, $\dim B_{r+1}$ itself occurs on the right side of \eqref{star}. Since $\dim(\Soc B)_{r+1}\le\dim B_{r+1}$ we obtain
\begin{equation}\label{mid}
 \dim B_{r+1}\ge \tfrac12\binom{2r+2}{r+1}\beta_r=\binom{2r+1}{r+1}\beta_r
 \quad (X=M).
\end{equation}

\section{Hilbert functions of quotients by split forms}\label{splitsec}

The split case of the Eisenbud--Green--Harris conjecture, proved by Abedelfatah \cite[Theorem 3.4]{Ab}, realizes the Hilbert function below by a monomial quotient with prescribed pure powers. Together with normalized matching for products of chains \cite[Lemma 4.2]{NSym}, this implies the next lemma. We include a direct proof.

\begin{lemma}\label{match}
Let $I$ be a homogeneous ideal in a polynomial ring $S$ in $N$ variables. Suppose $I$ contains a regular sequence $f_1,\ldots,f_k$, each $f_i$ a product of $p_i$ linear forms. Set
\[
 H_j=\dim(S/I)_j,\qquad
 P_j=[t^j](1-t)^{k-N}\prod_{i=1}^k(1+t+\cdots+t^{p_i-1}).
\]
For each integer $j\ge0$ with $P_{j+1}>0$, we have
\begin{equation}\label{ratio}
 \frac{H_{j+1}}{P_{j+1}}\le \frac{H_j}{P_j}.
\end{equation}
\end{lemma}
\begin{proof}
Induct on $k$. For $k=0$ take a monomial initial ideal. Its standard monomials are closed under division. Weight the edge from $x^\alpha$ of degree $j$ to $x^{\alpha+e_i}$ by $\alpha_i+1$. The total incoming weight at any standard monomial of degree $j+1$ is $j+1$, all from standard monomials. Each monomial of degree $j$ has outgoing weight $N+j$. Thus $(j+1)H_{j+1}\le(N+j)H_j$, as needed.

For $k>0$ write $f_1=u_1\cdots u_p$, where the order of the linear factors will be chosen below, and put
\[
 I_a=I:(u_1\cdots u_a),\qquad
 A^a_i=\dim(S/(I_a,u_{a+1}))_i\qquad(0\le a<p).
\]
Here $I_0=I$, $I_p=S$, and all negative subscripts on dimensions denote zero. The exact sequences for successive multiplications by $u_{a+1}$ give
\[
 H_i=\sum_{a=0}^{p-1} A^a_{i-a},\qquad
 P_i=\sum_{a=0}^{p-1} D_{i-a},\qquad
 D_i=[t^i](1-t)^{k-N}\prod_{b=2}^k(1+t+\cdots+t^{p_b-1}).
\]
In $S/(u_{a+1})$ the images of $f_2,\dots,f_k$ form a regular sequence. Indeed replacing $f_1$ by one of its factors enlarges its joint ideal with $f_2,\dots,f_k$, so the height is still $k$ by the height theorem. Use Cohen--Macaulayness and eliminate $u_{a+1}$. Consequently $A_i^a\le D_i$ and $A_i^a/D_i$ is nonincreasing in $i$ on the support by induction.

For our fixed $j$, successively choose $u_{a+1}$ among the remaining factors to maximize $A^a_{j-a}$. For $a<p-1$, the factor subsequently chosen as $u_{a+2}$ was also available at this step. Hence $A^a_{j-a}$ is at least the dimension of $(S/(I_a,u_{a+2}))_{j-a}$. Enlarging $I_a$ to $I_{a+1}$ gives
\[
 A^a_{j-a}\ge A^{a+1}_{j-a}\quad(0\le a<p-1).
\]
For $q=j,j+1$, let $U_q$ have probabilities $\Pr(U_q=a)=D_{q-a}/P_q$ for $0\le a<p$. We can couple them so that
\begin{equation}\label{couple}
 U_j\le U_{j+1}\le U_j+1.
\end{equation}
Indeed $D$ has no internal zeros and is log-concave. To see this, its factors have coefficient sequences consisting of consecutive ones from position zero, either finite or infinite. Their upper triangular Toeplitz matrices have nonnegative two-by-two minors, as does the product by Cauchy--Binet on finite truncations. Thus for $a<b$ we have
\[
 D_{j-a}D_{j+1-b}\ge D_{j-b}D_{j+1-a}.
\]
Summing over $a\le h<b$ gives $\Pr(U_j\le h)\ge\Pr(U_{j+1}\le h)$ for each $h$. Also $U_j+1$ uses the same weights $D_{j+1-a}$ as $U_{j+1}$ but on $1\le a\le p$ instead of $0\le a<p$, so is stochastically larger. Taking the two quantiles at a common uniform random number proves \eqref{couple}.

Now $H_q/P_q$ is the expectation of $A^{U_q}_{q-U_q}/D_{q-U_q}$. Summands for which $D_{q-a}=0$ have probability zero and $A^a_{q-a}=0$. In the coupling this ratio cannot increase. When the index stays put use induction, and when it increases use the choice of factors at a fixed degree. This proves \eqref{ratio}.
\end{proof}

Writing $s_j=\dim(\Soc(S/I))_j$, quotient further by this homogeneous socle subspace. It is an ideal concentrated in degree $j$ and leaves the next degree unchanged. Consequently
\begin{equation}\label{step}
 \frac{H_{j+1}}{P_{j+1}}\le \frac{H_j-s_j}{P_j}.
\end{equation}

\section{Comparing the coefficients}\label{coeffsec}

The ratios $P_j/\binom mj$ in \eqref{series} can decrease. The following conditional comparison suffices because Betti numbers are integers.

\begin{lemma}\label{cross}
Let $m\ge2$ be any integer and assume $D\ge m$. For $1\le j<m$, if $P_j\ge\binom mj$, then
\begin{equation}\label{crossineq}
 \frac{P_{j+1}}{\binom m{j+1}}>\frac{P_j}{\binom mj},
\end{equation}
except when $k=m$, $p_i=2$ for all $i$ and $\ell=0$. In that case $P_j=\binom mj$ for all $j$.
\end{lemma}
\begin{proof}
For $D=m$ the polynomial in \eqref{series} is coefficientwise bounded by $(1+t)^{m-\ell}$ since $1+\cdots+t^{p_i-1}\le (1+t)^{p_i-1}$ coefficientwise. When $\ell>0$ this gives $P_j<\binom mj$ throughout the indicated range. When $\ell=0$ and some $p_i\ge3$, compare that factor with $(1+t)^{p_i-1}$ after replacing all other factors by their binomial bounds. Its deficit is positive at degrees $1,\dots,p_i-2$, and the other binomial factors fill every degree from zero through $m-(p_i-1)$. This proves strict inequality in all interior degrees.

Suppose $D>m$. Let $b$ count the pairs $p_i=2$. If $b\ge m$, factor out $(1+t)^m$. The remaining series has nonnegative coefficients, with positive linear coefficient. For every $a\ge1$, $\binom m{j-a}/\binom mj$ is zero for $j<a$ and strictly increases thereafter up to degree $m$. This proves \eqref{crossineq}. In particular this case covers every perfect matching with $k>m$, since then $P(t)=(1+t)^m((1+t)/(1-t))^{k-m}$.

For $b<m$, set $q=m-b$ and write
\[
 P(t)=(1+t)^b T(t),\qquad
 T(t)=\frac{\prod_{p_i\ge3}(1+t+\cdots+t^{p_i-1})}{(1-t)^{D-m}}.
\]
Let $T_i=[t^i]T(t)$ and $c=n-m-b$. These coefficients count the degree-$i$ monomials on $c$ variables with exponents bounded by $p_v-1$ on the corresponding finite factors $v$. At least one variable has unbounded exponent. We claim
\begin{equation}\label{occupation}
 (i+1)T_{i+1}\ge cT_i.
\end{equation}
Use the weights $\alpha_v+1$ from Lemma~\ref{match} and a uniformly random admissible monomial $x^\alpha$ of degree $i$. Its expected outgoing weight is
\[
 c+i-\sum_{v\text{ bounded}}p_v\Pr(\alpha_v=p_v-1).
\]
For a bounded variable $v$, replacing $p_v-1$ copies by one and transferring $p_v-2$ copies to a fixed unbounded variable is an injection into the monomials with exponent one at $v$. These two exponent events are disjoint since $p_v\ge3$. Thus $\mathbb E\alpha_v\ge p_v\Pr(\alpha_v=p_v-1)$. Summing bounds the loss by $i$. Each admissible monomial of degree $i+1$ receives total weight $i+1$, proving \eqref{occupation}.

Fix $\lambda\ge1$. If $i\ge1$ and $T_i\ge\lambda\binom qi$, then
\[
 T_{i+1}>\lambda\binom q{i+1}.
\]
For $i\ge q$ this is immediate. Otherwise $\binom{c+i-1}i\ge T_i\ge\binom qi$ implies $c\ge q-i+1$. Apply \eqref{occupation} and use $c>q-i$.

To conclude take $\lambda=P_j/\binom mj\ge1$ and $e_i=T_i-\lambda\binom qi$. Then $e_0\le0$ and once any $e_i$ with $i\ge1$ is nonnegative, all later terms are positive. By construction
\[
 \sum_{i=0}^j\binom b{j-i}e_i=0.
\]
If $e_j<0$, all earlier terms are nonpositive and the last term has weight one, a contradiction. Thus $e_j\ge0$ and $e_{j+1}>0$. Replacing $j$ by $j+1$ in just the binomial weights multiplies the nonzero weights by $(b-j+i)/(j+1-i)$, nonnegative and increasing in $i$. The weighted sum over $0\le i\le j$ thus stays nonnegative, since all negative terms precede all positive terms and any previously zero weights remain zero. Adding $e_{j+1}$ gives a strictly positive sum, as required.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{equality}

For $D=d$ every facet of $M$ is a facet of $L$. If $\ell>0$, deleting one of the unconstrained vertices from a facet gives a ridge lying in only one facet of $L$, impossible in $M$. If $\ell=0$, $L$ is a join of simplex boundaries and is a sphere. Starting at any facet of $M$, both facets incident to each ridge must belong to $M$. The facet adjacency graph is connected since one can change the omitted vertex in each block independently. Thus $M=L$. We have $P_s=0$ by symmetry of the coefficients of the product in \eqref{series}, of degree $d=2s-1$.

Now take $D\ge m$. The face ring
\[
 Q=\kk[L]=\kk[x_v:v\in V(M)]\big/\left(\prod_{v\in A_i}x_v:1\le i\le k\right)
\]
is a complete intersection of dimension $D$ since the monomials involve disjoint sets of variables. It maps onto $R=\kk[M]$. Take $m$ generic linear forms $W$, regular on $Q$ and simultaneously as in Lemma~\ref{vanish}. In the polynomial ring on $N=n-m$ variables obtained by killing the forms, the $k$ products still form a regular sequence by height. Hence
\[
 H_j=\dim B_j\le\dim(Q/(W))_j=P_j,\qquad B=R/(W),
\]
and Lemma~\ref{match} applies to $B$.

If $P_s=0$, Lemma~\ref{cross} shows that $P_j<\binom mj$ for $1\le j<s$, since a single reverse inequality would propagate to degree $s$. By \eqref{soclebound}, all $\beta_i$ with $i<r$ vanish. Equation \eqref{mid} gives $\beta_r=0$, proving the claim. Otherwise every $P_j$ through $P_s$ is positive. Telescoping \eqref{step} and inserting \eqref{soclebound} and \eqref{mid}, we get
\begin{equation}\label{wt}
 1\ge \frac{H_s}{P_s}+\sum_{j=1}^{s-1}\frac{\dim(\Soc B)_j}{P_j}
 \ge \frac{\binom ms}{2P_s}\beta_r
     +\sum_{j=1}^{s-1}\frac{\binom mj}{P_j}\beta_{j-1}.
\end{equation}
Whenever $\beta_{j-1}\ne0$ in this sum, $P_j\ge\binom mj$ since $P_j\ge H_j\ge\dim(\Soc B)_j\ge\binom mj\beta_{j-1}$ and $\beta_{j-1}$ is an integer. Iterating Lemma~\ref{cross} gives $P_j/\binom mj\le P_s/\binom ms$, strictly outside the exception. Consequently the last expression in \eqref{wt} is at least
\[
 \frac{\binom ms}{2P_s}\left(\beta_r+2\sum_{i=0}^{r-1}\beta_i\right).
\]
This proves \eqref{result} using $\binom ms=2\binom ds$ and \eqref{total}.

For the exceptional case $P_s/\binom ds=2$, so \eqref{total} and its Euler counterpart give exactly the stated criterion. Otherwise for $P_s>0$ equality forces $\beta_i=0$ for $i<r$ and $H_s=P_s$. Lemma~\ref{match} implies that $Q/(W)\to B$ is an isomorphism in all degrees through $s$.

Every squarefree monomial with support $F\in L$, $|F|\le s$, survives in $Q/(W)$ for generic $W$. We check this by specialization. First identify the variables of each block $A_i$ with a single variable $y_i$. This leaves the complete intersection on the $y_i$ with relations $y_i^{p_i}=0$, tensored with a polynomial ring on the $\ell$ unconstrained vertices. If $\ell=0$, every indicated monomial survives. When $\ell>0$ and $D>m$, identify all unconstrained variables with a single further indeterminate and all indicated monomials still survive. In these two cases we have imposed $D$ and $D-1$ forms, respectively. The dimension drops by exactly that number. Since $Q$ is Cohen--Macaulay, the forms constitute a regular sequence. We may retain only the first $m$ forms, as survival in the further quotient implies survival in the earlier one. If $\ell>0$ and $D=m$, the inequality $P_s>0$ gives $\sum_i(p_i-1)\ge s$. Send each unconstrained variable belonging to $F$ to a $y_i$ so that no total exponent exceeds $p_i-1$. This is possible since the unused capacity is sufficient. Send the other unconstrained variables to zero. The resulting $m$ forms are regular, as the final quotient is Artinian. Nonvanishing is open on the regular locus by the constant Hilbert function and the rank test for adjoining the monomial to $(W)_{|F|}\subset Q_{|F|}$. Take the intersection over the finitely many $F$. The isomorphism in degrees through $s$ now implies $F\in M$ for every such $F$.

In the exceptional case the equality criterion has the following interpretation. Either $\beta_r=2$ and all lower $\beta_i$ vanish, or $\beta_r=0$ and exactly one lower $\beta_i$ equals one, with $i\equiv r\pmod 2$, all others being zero. This follows from \eqref{total}. In the first case \eqref{mid} forces $H_s=P_s$, hence the full $r$-skeleton. In the second, \eqref{soclebound} forces $H_{i+1}=P_{i+1}$, so the same argument gives the full $i$-skeleton. The full $(i+1)$-skeleton would imply $\widetilde H_i(M;\kk)=\widetilde H_i(L;\kk)=0$, since $L$ is a $(2r+1)$-sphere. Thus some $(i+1)$-face is absent.

Conversely assume that $M$ contains the $r$-skeleton of $L$. Define
\[
 h(t)=\sum_{F\in M} t^{|F|}(1-t)^{d-|F|}=\sum_{i=0}^d h_i t^i .
\]
The generalized Dehn--Sommerville identity gives
\begin{equation}\label{ds}
 h_{r+1}-h_r=(-1)^r\binom{d}{r}(\chi(M)-2).
\end{equation}
For completeness, $t^dh(1/t)=\sum_{F\in M}(t-1)^{d-|F|}$. Expand $1=(t+(1-t))^{|F|}$ in each summand and group by the chosen subset $G\subseteq F$. The coefficient multiplying $t^{|G|}(1-t)^{d-|G|}$ is $\sum_{F\supseteq G}(-1)^{d-|F|}$. This is one for $G\ne\varnothing$ by the Euler characteristic of its link, and $\chi(M)-1$ for $G=\varnothing$ since $d$ is odd. Thus $t^dh(1/t)-h(t)=(\chi(M)-2)(1-t)^d$, giving \eqref{ds}.

By the skeleton assumption $h_s-h_{s-1}$ equals the degree-$s$ coefficient of
\[
 (1-t)^m\sum_{F\in L}\left(\frac{t}{1-t}\right)^{|F|}
   =(1-t)^m\operatorname{Hilb}(Q,t)=P(t).
\]
Here each term counts the monomials with the specified support. Thus \eqref{ds} proves sufficiency.\hfill$\square$
\section{An upper bound for every \texorpdfstring{$h$}{h}-number}\label{buch}

For blocks of equal size, Novik \cite[Theorem 4.4 and Corollary 4.5]{NSym} proved the following bound for $n\ge 3d-2$, and through degree $q\le d$ for $n\ge 2d+q-2$. For Cohen--Macaulay complexes the bound with unequal blocks follows from a stronger result of Browder \cite[Theorem 1]{Br}. Here we allow arbitrary block sizes and remove the vertex restriction for Buchsbaum complexes. A pure simplicial complex is Buchsbaum over a field if the link of every nonempty face has vanishing reduced homology below the top degree over that field. No assumption on the homology of the whole space is imposed.

In this section the dimension $d-1$ is arbitrary, with $d\ge2$. As before let $L$ consist of all subsets of $n$ vertices avoiding the disjoint sets $A_1,\ldots,A_k$, with $|A_i|=p_i\ge2$ and $D=n-k\ge d$. Put
\[
 U_j=[t^j](1-t)^{d-D}\prod_{i=1}^k(1+t+\cdots+t^{p_i-1}),
 \qquad C_j=\binom dj.
\]
These $U_j$ for $j\le d$ are the $h$-numbers of the $(d-1)$-skeleton of $L$. This follows by counting monomials by support as in Section~\ref{equality}. In particular the bounds are sharp. The complex $L$ is a join of simplex boundaries and a simplex, so all its face links, including the link of the empty face, are balls or spheres (allowing the sphere of dimension $-1$). Truncating to the $(d-1)$-skeleton truncates each retained face link to its new dimension and preserves the vanishing of reduced homology below that dimension.

\begin{theorem}\label{hbound}
Let $X\subseteq L$ be Buchsbaum of dimension $d-1$ on the given vertex set, over any field. Then
\[
 h_j(X)\le U_j\qquad(0\le j\le d).
\]
If $D>d$, equality at an index $j$ is equivalent to $X$ containing every face of $L$ of size at most $j$.
\end{theorem}

\begin{proof}
As usual extend the coefficient field to an infinite one. Write $\beta_i$ for reduced Betti numbers of $X$ and take $d$ generic linear forms on $\kk[X]$. Let $H_j$ and $s_j$ be the quotient and socle dimensions in degree $j$. We use
\begin{align}
 H_j&=h_j(X)+C_j\sum_{a=1}^{j-1}(-1)^{j-a-1}\beta_{a-1}
                   &&(1\le j\le d),\label{schenzel}\\
 s_j&\ge C_j\beta_{j-1} &&(1\le j<d).\label{socbuch}
\end{align}
These are the Schenzel formula and the socle bound of Novik and Swartz \cite{NS}. To see both within the proof of Lemma~\ref{kos}, use its double complex with just $d$ forms. Every row below $d$ is still concentrated in the indicated internal degree by the Buchsbaum hypothesis. No differential can enter the terms in total degree zero or less in these lower rows from row $d$, since it would start left of column $-d$. Thus the filtration gives \eqref{socbuch}. In negative total degree $-b$, the internal degree $j$ component of Koszul homology has dimension $C_j\beta_{j-b-1}$ for $1\le b<j$ and is zero for $b\ge j$. Indeed the only possible term is in column $-j$ and row $j-b$. Taking the degree-$j$ Euler characteristic of the Koszul complex gives
\[
 h_j(X)=[t^j](1-t)^d\operatorname{Hilb}(\kk[X],t)
 = H_j+C_j\sum_{b=1}^{j-1}(-1)^b\beta_{j-b-1}.
\]
Putting $a=j-b$ proves \eqref{schenzel}.

The argument with $Q=\kk[L]$ in Section~\ref{equality} applies with $d$ forms, so $H_j\le U_j$ and \eqref{step} holds with $P$ replaced by $U$. For any $a<d$ with $\beta_{a-1}>0$, \eqref{socbuch} gives $U_a\ge C_a$. Apply Lemma~\ref{cross} with $m=d$. Hence for each such $a$,
\begin{equation}\label{growh}
 U_j/C_j\ge U_a/C_a\qquad (a<j\le d),
\end{equation}
strictly when $D>d$.

Fix $1\le j\le d$. If $U_j=0$, \eqref{growh} excludes every $\beta_{a-1}>0$ with $1\le a<j$, and the result follows from \eqref{schenzel}. Otherwise the $U_i$ are positive through degree $j$. Telescoping \eqref{step} up to that degree gives
\[
 U_j-h_j(X)
 \ \ge\
 C_j\sum_{a=1}^{j-1}\left(
   \frac{U_j/C_j}{U_a/C_a}+(-1)^{j-a-1}
 \right)\beta_{a-1}\ \ge\ 0.
\]
The last inequality is \eqref{growh}. Degree zero gives equality directly. When $D>d$, equality forces $\beta_{a-1}=0$ for every $1\le a<j$, hence $H_j=U_j$. Lemma~\ref{match} now yields $H_i=U_i$ for $0\le i\le j$. The specialization argument of Section~\ref{equality} with $d$ forms then proves necessity of the skeleton condition. Its sufficiency follows from the definition of $h_j$.
\end{proof}

\paragraph{The centrally symmetric case.} Suppose $n=2k$ and the nonedges include a perfect matching. Here $U(t)=(1+t)^d((1+t)/(1-t))^{k-d}$, so $U_j/C_j$ is nondecreasing directly by the binomial comparison in Lemma~\ref{cross}. For centrally symmetric complexes the numerical $h$-bound can also be obtained by combining the multicomplex construction of Novik and Swartz \cite[arXiv version, proof of Theorem 4.5]{NS} with normalized matching \cite[Lemma 4.2]{NSym} and the summation above.

For a closed homology $(d-1)$-manifold with the Euler characteristic of a sphere and such a matching, apply Theorem~\ref{hbound} through degree $\lfloor d/2\rfloor$. A cs-$\lfloor d/2\rfloor$-neighborly sphere on $2k$ vertices contains all sets of at most $\lfloor d/2\rfloor$ vertices avoiding antipodal pairs. Its $h$-numbers therefore attain these bounds. Such spheres exist for $k\ge d$ by Novik and Zheng \cite{NZ} when $d\ge4$. For $d=2,3$ use the $2k$-gon and the suspension of the $(2k-2)$-gon, respectively. Dehn--Sommerville symmetry gives the bounds in the remaining degrees, and $f_{j-1}=\sum_{i=0}^j\binom{d-i}{j-i}h_i$ gives the face bounds.

For centrally symmetric manifolds, Novik \cite[Theorems 5.6 and 5.7]{NSym} records the face bounds in odd dimensions and proves them in even dimension $2r$ for $\chi=2$ and $n\ge5r$. The argument above removes the latter size restriction. The question for general Eulerian complexes in \cite[Section 8]{ICM} allows links with lower homology and remains outside this argument.

\paragraph{Two checks on the hypotheses.}
For the coefficient comparison in Lemma~\ref{cross}, take $m=6$ with one prescribed nonface of size three and five other vertices. Then $D=7$ and the series is $(1+t+t^2)/(1-t)$. In particular,
\[
  \frac{P_1}{\binom61}=\frac{1}{3}>\frac{1}{5}=\frac{P_2}{\binom62}.
\]
The premise $P_1\ge\binom61$ fails. This example illustrates why the proof tests the ratios only in degrees for which a Betti number contributes.

For a check of the equality statement, take $r=3$ and $k=8$ with eight prescribed pairs. The bound in Theorem~\ref{main} is two. In the Klee--Novik example $\partial B(1,8)$ triangulating $S^1\times S^5$ \cite[Section~5]{KN}, the total Betti number is four and $\chi=0$. Thus equality holds even though the complex cannot contain the entire $3$-skeleton of the cross-polytope boundary. Such containment would force $b_1=0$.

\paragraph{AI assistance and finite checks.} ChatGPT was used to develop the proof, draft the paper and write and run \texttt{anc/Sparla\_Check.py}. Parts of the work have been checked and understood by a human. The script checks coefficient identities, the stochastic inequalities in Lemma~\ref{match}, and Hilbert functions and socle dimensions in small examples. The proofs are independent of the script.

\end{document}